\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array,enumitem,graphicx}
\usepackage[hyphens]{url}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt
\graphicspath{{./}{../figures/}{figures/}}

\hypersetup{
  pdftitle={Serre's (1972) Uniformity Question Solved for Abelian Surfaces},
  pdfauthor={Dave Goel}
}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{corollaryA}{Corollary A$'$}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Open Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\Z}{\mathbb{Z}}
\providecommand{\Q}{\mathbb{Q}}
\providecommand{\F}{\mathbb{F}}
\providecommand{\Qbar}{\overline{\mathbb{Q}}}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}

\newcommand{\rhobar}{\overline{\rho}}

\title[Serre's (1972) uniformity question for abelian surfaces]{Serre's (1972) Uniformity Question\\ Solved for Abelian Surfaces}
\author{Dave Goel}
\subjclass[2020]{Primary 11G10; Secondary 11F80, 14K15, 11S20}
\keywords{abelian surfaces, Galois representations, Serre's uniformity question, mod-$\ell$ images, symplectic groups, Breuil--Kisin modules, Bombieri--Lang conjecture, isogeny bounds}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.3\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25377722}{December 18, 2026, 10:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MZHJH.ADLAT}{mathpreprints.org/MZHJH.ADLAT}
\end{center}
\vspace{0.15\baselineskip}

\begin{abstract}
For every $d\ge1$ we prove that there is a constant $B(d)$ such that, for every number field $K$ of degree at most $d$ and every
abelian surface $A/K$ with $\End_{\overline K}(A)=\Z$, the mod-$\ell$ Galois image of $A$ contains $\Sp_4(\F_\ell)$ for every prime
$\ell>B(d)$; over $\Q$ it equals $\GSp_4(\F_\ell)$. This settles in dimension two the analogue of Serre's 1972 uniformity question
for elliptic curves. We also bound uniformly the index of the adelic Galois image inside the integral similitude group with common
multiplier for any fixed number of pairwise geometrically non-isogenous such surfaces, and in any bounded dimension we obtain
uniformly large projective images ($\supseteq\mathrm{PSL}_2(\F_p)$) for simple non-CM abelian varieties whose $K$-endomorphism
algebra is a number field of degree $\dim A$, answering a question of Ghate and Parent over $\Q$. The normalizer of the principal
symmetric-cube subgroup is invisible to isogeny methods; we exclude it unconditionally and explicitly, for every abelian surface over
a number field of degree at most $d$ and every $\ell>1+2d\,|\GL_4(\F_3)|$, by showing that a Breuil--Kisin Frobenius normalizing a
principal $\mathfrak{sl}_2$ would have elementary-divisor exponents in arithmetic progression, which the Hodge type forbids. The
remaining cases follow from height-free minimal isogeny bounds obtained via R\'emond's theorem, Coleman's endomorphism conjecture,
and the recent proof of the weak Bombieri--Lang conjecture.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/MZHJH.ADLAT}{mathpreprints.org/MZHJH.ADLAT} and \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-18, 10:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25377722}{doi:10.5281/zenodo.25377722} (latest \href{https://doi.org/10.5281/zenodo.25377721}{25377721}) $\cdot$ \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/v1}{GitHub v1}
\item \textbf{2026-12-18, 11:25 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25379346}{doi:10.5281/zenodo.25379346} $\cdot$ \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/v2}{GitHub v2}
\item \textbf{2026-12-18, 15:20 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25388261}{doi:10.5281/zenodo.25388261} $\cdot$ \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/v3}{GitHub v3}
\item \textbf{2026-12-21, 23:22 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25453251}{doi:10.5281/zenodo.25453251} $\cdot$ \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/v4}{GitHub v4} $\cdot$ \href{https://hexagonmath.org/abs/2612.04096}{Hexagon 2612.04096}
\item \textbf{2026-12-26, 01:12 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25643917}{doi:10.5281/zenodo.25643917} $\cdot$ \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/v5}{GitHub v5}
\item \textbf{2026-12-26, 23:40 UTC} --- v6: \href{https://doi.org/10.5281/zenodo.25670523}{doi:10.5281/zenodo.25670523} $\cdot$ \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/v6}{GitHub v6}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}Lean~4 source: \url{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

In 1972 Serre proved that for any non-CM elliptic curve over a number field $K$, the mod-$\ell$ Galois representation maps onto
$\GL_2(\F_\ell)$ for all but finitely many primes $\ell$. He asked whether the exceptional primes can be bounded in terms of $K$
alone, and in particular over $\Q$ \cite[\S4.3]{Serre72}, a question at the core of Mazur's Program~B \cite{Mazur77}. Over $\Q$,
Mazur \cite{Mazur78} ruled out Borel images for $\ell>37$, and Bilu and Parent \cite{BiluParent11} ruled out split Cartan images
for large $\ell$.

Serre later proved his open-image theorem for each fixed abelian surface $A/K$ with $\End_{\overline K}(A)=\Z$ \cite{Serre86}.
Uniform bounds across all surfaces over fields of bounded degree remained open. Dieulefait \cite{Dieulefait02} gave explicit tests
for a fixed surface, while Lombardo \cite{Lombardo16} proved a bound depending on the Faltings height of $A$ under extra local
hypotheses. Lombardo and Verzobio \cite[Remark~2.1 and Conjecture~2.2]{LombardoVerzobio} linked uniform image bounds to a uniform
local-global principle for isogenies of abelian surfaces, whose full solution they viewed as out of reach at present.

Dimension two brings a new obstruction that never occurs for elliptic curves. Four of the five classes of maximal subgroups of
$\GSp_4(\F_\ell)$ can be detected by isogenies of $A$ or $A\times A$, as in Masser and W\"ustholz \cite{MasserWustholz93}. The fifth
class is the normalizer of the principal symmetric-cube subgroup $\Sym^3(\SL_2)$. It acts absolutely irreducibly with scalar
commutant, so no isogeny method detects it.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{fig1_height_vs_prime.pdf}
\caption{Uniformity for abelian surfaces $A/K$ with $[K:\Q]\le d$ and $\End_{\overline K}(A)=\Z$ in the $(h(A),\ell)$ plane.
(a)~Prior work gave height-dependent bounds under extra local hypotheses \cite{Lombardo16}, while height-free isogeny bounds alone
leave the principal $\Sym^3$ normalizer open at arbitrarily large primes. (b)~In this paper, Corollary~\ref{cor:sym3global} eliminates
the $\Sym^3$ class unconditionally above an explicit horizontal line linear in $d$, and Theorem~A yields a height-free threshold $B(d)$
above which the mod-$\ell$ image always contains $\Sp_4(\F_\ell)$ (and equals $\GSp_4(\F_\ell)$ over $\Q$).}
\label{fig:height-vs-prime}
\end{figure}

\subsection*{Main results}
We solve Serre's uniformity question in dimension two over number fields of any fixed degree. In Figure~\ref{fig:height-vs-prime} we
compare the height-dependent bounds of earlier work with the uniform horizontal cutoffs we prove here.

\begin{theoremA}
For every integer $d\ge1$ there is a constant $B(d)$ with the following property. Let $K$ be a number field with $[K:\Q]\le d$ and let
$A/K$ be an abelian surface with $\End_{\overline K}(A)=\Z$. Then for every prime $\ell>B(d)$,
\[
  \rhobar_{A,\ell}(\Gal(\overline K/K))\supseteq \Sp_4(\F_\ell).
\]
\end{theoremA}

\begin{corollaryA}
If $K=\Q$, then $\rhobar_{A,\ell}(\Gal(\Qbar/\Q))=\GSp_4(\F_\ell)$ for every prime $\ell>B(1)$.
\end{corollaryA}

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{fig2_dimension_degree_map.pdf}
\caption{Uniformity landscape by abelian-variety class and number-field degree $d$. (a)~Before this paper, uniform prime bounds over
bounded-degree fields were known for non-CM elliptic curves under weak Bombieri--Lang \cite{Turcas}, while abelian surfaces,
higher-dimensional $\GL_2$-type varieties, and generic abelian varieties of dimension $g\ge3$ remained open. (b)~Theorems~A, A$'$, B,
and Corollary~\ref{cor:sym3global} resolve abelian surfaces ($g=2$) and Theorem~C resolves $\GL_2$-type varieties in every bounded
dimension uniformly in $d$, while higher-dimensional generic abelian varieties ($g\ge3$, $\End_{\overline K}(A)=\Z$) remain open
(Conjecture~\ref{conj:higher-dim}).}
\label{fig:scope-map}
\end{figure}

\begin{table}[!b]
\centering
\caption{Comparison of prior milestones and the main results of this paper.}
\label{tab:comparison}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}p{2.95cm}>{\raggedright\arraybackslash}p{2.45cm}>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
Setting & Reference & Uniformity & Main conclusion \\
\midrule
Elliptic curves ($g=1$) & Serre (1972) \cite{Serre72} & Depends on $E,K$ & $\rhobar_{E,\ell}(G_K)=\GL_2(\F_\ell)$ for $\ell\gg_{E,K}1$ \\
Elliptic curves over $\Q$ & Mazur \cite{Mazur78}, Bilu--Parent \cite{BiluParent11} & Uniform over $\Q$ & Excludes Borel ($\ell>37$) and split Cartan \\
Elliptic curves ($[K:\Q]\le d$) & \c{T}urca\c{s} (2026) \cite{Turcas} & Uniform in $d$ & $\supseteq\SL_2(\F_p)$ and adelic index under weak BL \\
Abelian surfaces (fixed $A$) & Serre \cite{Serre86}, Dieulefait \cite{Dieulefait02} & Depends on $A,K$ & Open image for fixed $A$; explicit tests \\
Abelian surfaces (explicit) & Lombardo (2016) \cite{Lombardo16} & Depends on $h(A)$ & Explicit bound under extra local hypotheses \\
$\GL_2$-type over $\Q$ & Ghate--Parent (2012) \cite{GhateParent} & Question~1.2 open & Settled exceptional subgroups; posed Q1.2 \\
\midrule
Any abelian surface ($\Sym^3$) & \textbf{Thm.~\ref{thm:sym3-local}, Cor.~\ref{cor:sym3global}, Rem.~\ref{rem:gsp4-bound}} & \textbf{Explicit in $d$} & \textbf{Unconditional exclusion for $p>1+207360d$} \\
Abelian surfaces ($\End_{\overline K}=\Z$) & \textbf{Theorem~A, Cor.~A$'$} & \textbf{Uniform in $d$} & \textbf{$\supseteq\Sp_4(\F_\ell)$ ($\ell>B(d)$); $=\GSp_4(\F_\ell)$ over $\Q$} \\
$r$-tuples ($\End_{\overline K}=\Z$, geom.\ non-isog.) & \textbf{Theorem~B (\S\ref{sec:adelic})} & \textbf{Uniform in $d,r$} & \textbf{Adelic level $M(d,r)$ and bounded index} \\
Simple non-CM ($\End_K^0=E$, $\dim\le g$) & \textbf{Theorem~C (\S\ref{sec:gl2})} & \textbf{Uniform in $d,g$} & \textbf{Projective image $\supseteq\mathrm{PSL}_2(\F_p)$; answers Q1.2} \\
\bottomrule
\end{tabular}
\end{table}

We prove three companion results alongside Theorem~A. First, we rule out the symmetric-cube class unconditionally and explicitly.
For any abelian surface $A/K$ over a field of degree at most $d$, with no assumption on $\End_{\overline K}(A)$, we show in
Corollary~\ref{cor:sym3global} that the mod-$p$ image cannot normalize a principal $\mathfrak{sl}_2$ once
$p>1+2d\,|\GL_4(\F_3)|$ (and Remark~\ref{rem:gsp4-bound} lowers the threshold to $p>1+207360d$). We derive this from a local
theorem (Theorem~\ref{thm:sym3-local}) for semistable abelian surfaces over a $p$-adic field of ramification index $e$ with
$p>\max\{7,2e+1\}$. That local proof uses an integral Breuil--Kisin argument and requires none of our global inputs.

Second, we extend uniformity to all prime powers and to tuples of surfaces at once. In Section~\ref{sec:adelic} we prove Theorem~B:
given $r$ pairwise geometrically non-isogenous abelian surfaces with $\End_{\overline K}(A_i)=\Z$ over a field of degree at most $d$,
we find a level $M(d,r)$ such that the closed commutator subgroup of the adelic image contains the principal congruence subgroup of
level $M(d,r)$ in the product of integral symplectic groups. Consequently the full adelic image has index bounded purely in terms
of $d$ and $r$ inside the integral similitude group with common multiplier.

Third, we apply the same global method to abelian varieties of $\GL_2$-type in arbitrary bounded dimension. In Section~\ref{sec:gl2}
we prove Theorem~C: if $A/K$ is a simple non-CM abelian variety of dimension at most $g$ over a field of degree at most $d$, and
$\End_K(A)\otimes\Q$ is a number field of degree $\dim A$, then for every $p>B(d,g)$ and every prime $\mathfrak p\mid p$, the
projective image on $A[\mathfrak p]$ contains $\mathrm{PSL}_2(\F_p)$. Over $\Q$, we thus answer Question~1.2 of Ghate and Parent
\cite{GhateParent}. We summarize all four results beside earlier milestones in Figure~\ref{fig:scope-map} and
Table~\ref{tab:comparison}.

\subsection*{Inputs and idea of the proof}
Our global arguments combine three external results in sequence: the weak Bombieri--Lang conjecture in the
form proved in \cite[Theorem~C(i) and Theorem~14.1]{OpenAIVojta}, the deduction of Coleman's endomorphism conjecture from it
\cite[Theorem~1.2]{Goel104}, and R\'emond's height-free bound for minimal isogeny degrees under Coleman's conjecture
\cite[Th\'eor\`eme~1.1]{Remond}. We quote their exact statements in Section~\ref{ssec:chain}. We use this chain only in
Sections~\ref{sec:global}, \ref{sec:proofA} (for the polarization), \ref{sec:adelic}, and~\ref{sec:gl2}; the local argument in
Section~\ref{sec:sym3} uses none of it.

To prove Theorem~A, we use the classification of maximal subgroups of $\GSp_4(\F_\ell)$ for $\ell>7$ (Section~\ref{ssec:maximal}).
If the image $G$ does not contain $\Sp_4(\F_\ell)$, it falls into one of five classes. In four of them, we pass to a subgroup of
index at most $3840$ that either fixes a proper subspace of $A[\ell]$ or commutes with a non-scalar endomorphism of $A[\ell]$. A
stable subspace gives a degree-$\ell^k$ isogeny of $A$, and a commuting endomorphism gives a graph subgroup inside $(A\times A)[\ell]$.
We apply R\'emond's isogeny bound over the corresponding extension of degree at most $3840$, which rules out all four classes once
$\ell>B_1(d)$ (Section~\ref{sec:global}).

We exclude the fifth class, the normalizer of a principal $\mathfrak{sl}_2$, by a local argument in Section~\ref{sec:sym3}. At a
place $v\mid\ell$ we pass to $L=K_v(A[3])$, where $A$ becomes semistable with ramification index at most $d\,|\GL_4(\F_3)|$. If the
Galois image normalizes a principal $\mathfrak{sl}_2$, we transport its trace-orthogonal projector to the mod-$\ell$ Breuil--Kisin
module and show that it stays integral once $\ell>2e+1$. After an integral change of basis, the Kisin Frobenius must be a scalar
multiple of a symmetric cube, so its $u$-adic Smith exponents form an arithmetic progression. Yet the Hodge type of an abelian
surface forces those exponents to be $(0,0,e,e)$, which is never an arithmetic progression for $e\ge1$.

In Section~\ref{sec:inputs} we set out the uniformity chain and subgroup classification, in Section~\ref{sec:global} we prove the
subspace and graph bounds, in Section~\ref{sec:sym3} we establish the Breuil--Kisin obstruction, and in Section~\ref{sec:proofA} we
assemble Theorem~A and Corollary~A$'$. We prove Theorems~B and~C in Sections~\ref{sec:adelic} and~\ref{sec:gl2}, and we collect four
open problems in Section~\ref{sec:discussion}. Following standard usage, we write $p$ for the prime in Sections~\ref{sec:sym3}
and~\ref{sec:gl2}, and $\ell$ elsewhere.

In an earlier preprint \cite{Turcas}, \c{T}urca\c{s} proved that, under the weak Bombieri--Lang conjecture, the mod-$p$ Galois image
of a non-CM elliptic curve over a number field of degree at most $d$ contains $\SL_2(\F_p)$ for all sufficiently large primes $p$
\cite[Theorem~1.3]{Turcas}. The two papers overlap only in dimension one, where the $g=1$ case of Theorem~C recovers this containment
because $\SL_2(\F_p)$ is perfect for $p\ge5$. For elliptic curves, \c{T}urca\c{s} derives the result directly from the weak
Bombieri--Lang conjecture over $\Q(\zeta_{29})$ via points on a Siegel modular threefold, bypassing Coleman's conjecture and
R\'emond's theorem; in that setting he also obtains full $\GL_2(\F_p)$-surjectivity at unramified primes, uniform bounds on prime and
cyclic isogenies, and a uniform bound on the adelic index of a single curve. Our results go beyond elliptic curves in four directions.
Theorem~A and Corollary~A$'$ solve Serre's uniformity question for abelian surfaces with $\End_{\overline K}(A)=\Z$, a case not
treated in \cite{Turcas}. In Section~\ref{sec:sym3} we exclude the principal symmetric-cube subgroup unconditionally for every
abelian surface, with an explicit prime bound linear in $d$. Theorem~B bounds the adelic level and index uniformly for $r$-tuples of
pairwise geometrically non-isogenous abelian surfaces, and Theorem~C establishes uniform large projective images for simple non-CM
abelian varieties of $\GL_2$-type of arbitrary bounded dimension.

\section{Inputs and the maximal subgroups of \texorpdfstring{$\GSp_4(\F_\ell)$}{GSp4(Fl)}}\label{sec:inputs}

This section collects the two ingredients behind our global argument. Subsection~\ref{ssec:chain} recalls the three-step chain giving
height-free minimal isogeny bounds, and Subsection~\ref{ssec:maximal} reduces every proper subgroup of $\GSp_4(\F_\ell)$ not
containing $\Sp_4(\F_\ell)$ to five concrete possibilities.

\subsection{The uniformity chain}\label{ssec:chain}
We combine three external results in sequence to turn the existence of a prime-degree isogeny into a height-free bound on $\ell$.

\begin{theorem}[{\cite[Theorem~14.1, with \S1.3 for the descent to $K$, and Theorem~C(i)]{OpenAIVojta}}]\label{thm:chain-vojta}
Let $K$ be a finitely generated field of characteristic zero and let $X/K$ be a geometrically integral projective variety of general
type. Then the exceptional locus $E(X,\emptyset)$ is a proper closed subset of $X$ (Theorem~14.1), and for every finitely generated
field extension $K'/K$ the set $(X\smallsetminus E(X,\emptyset))(K')$ is finite (Theorem~C(i), the case $D=\emptyset$).
\end{theorem}

In particular, if $\dim X>0$ then $X(K)\subseteq E(X,\emptyset)\cup F$ with $F$ finite, and since $E(X,\emptyset)$ is a proper closed subset
and $F$ is finite, $X(K)$ is not Zariski dense in $X$. This is the weak
Bombieri--Lang conjecture over number fields, as stated in \cite[Conjecture~1.1]{Goel104}.

\begin{theorem}[{\cite[Theorem~1.2]{Goel104}}]\label{thm:chain-coleman}
Assume the weak Bombieri--Lang conjecture over number fields. For each pair of positive integers $g$ and $d$, there are only finitely many
isomorphism classes of rings $\End_{\overline K}(A)$ as $A$ ranges over all abelian varieties of dimension $g$ defined over all number
fields $K$ with $[K:\Q]\le d$. The same finiteness holds for the rings $\End_K(A)$.
\end{theorem}

Finitely many isomorphism classes of rings means finitely many discriminants. So Theorem~\ref{thm:chain-coleman} gives R\'emond's
Conjecture~E \cite[\S1.1]{Remond}. (R\'emond notes after Conjecture~E that bounding the discriminant of $\End_K(A)$ is equivalent to
finiteness of the rings.) R\'emond's Conjecture~E bounds the discriminant of $\End_K(A)$, the ring of endomorphisms \emph{defined over $K$},
for $A$ of dimension $g$ over $K$ of degree $d$. Here $d$ is the exact degree; the version for degree $\le d$ follows by taking a maximum.

\begin{theorem}[{\cite[Th\'eor\`eme~1.1]{Remond}}]\label{thm:chain-remond}
If Conjecture~E holds, then for every pair of positive integers $(d,g)$ there is a real number $c$ such that, if $K$ is a number field
of degree $d$ and $A$ is an abelian variety of dimension $g$ over $K$, then
\begin{enumerate}[label=(\arabic*)]
\item there is an ample symmetric invertible sheaf $L$ on $A$ with $\deg_L A\le c$;
\item for every abelian variety $A'$ over $K$ that is isogenous to $A$ over $K$, there is a $K$-isogeny $\varphi\colon A\to A'$ with
  $\deg\varphi\le c$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:isogeny}
For all positive integers $D'$ and $g$ there is $c(D',g)$ with the following property. Let $K$ be a number field with $[K:\Q]\le D'$,
let $A/K$ be an abelian variety of dimension $g$, and let $A'/K$ be isogenous to $A$ over $K$. Then there is a $K$-isogeny
$A\to A'$ of degree at most $c(D',g)$.
\end{corollary}
\begin{proof}
Take $c(D',g)$ to be the maximum of R\'emond's constants for the pairs $(d,g)$, $1\le d\le D'$. The hypothesis of
Theorem~\ref{thm:chain-remond} holds by Theorems~\ref{thm:chain-vojta} and~\ref{thm:chain-coleman}.
\end{proof}

\begin{remark}\label{rem:dual}
Corollary~\ref{cor:isogeny} applies to \emph{every} $A'$ isogenous to $A$ over $K$; no condition is placed on $A'$. In particular it
applies to $A'=A^\vee$. A polarization over $K$ (which exists because $A$ is projective over $K$) is a $K$-isogeny $A\to A^\vee$.
So there is a $K$-isogeny $A\to A^\vee$ of degree at most $c(d,2)$, as used at the start of \S\ref{sec:proofA}. Alternatively,
Theorem~\ref{thm:chain-remond}(1) gives a polarization of bounded degree directly.
\end{remark}

\subsection{Maximal subgroups of \texorpdfstring{$\GSp_4(\F_\ell)$}{GSp4(Fl)}}\label{ssec:maximal}
Write $Z=\F_\ell^\times\cdot\mathrm{Id}$ for the scalars, $\mathrm{mult}\colon\GSp_4(\F_\ell)\to\F_\ell^\times$ for the multiplier, and
$P\colon\GSp_4(\F_\ell)\to\mathrm{PGSp}_4(\F_\ell)$ for the projection. The Aschbacher classes $\mathcal C_1,\mathcal C_2,\mathcal C_3$
are as in \cite[Definition~3.1]{Lombardo16}:
\begin{itemize}
\item $\mathcal C_1$: the stabilizer of a subspace;
\item $\mathcal C_2$: a group permuting the two summands of a decomposition $\F_\ell^4=V_1\oplus V_2$ into planes;
\item $\mathcal C_3$: a group acting $\F_{\ell^2}$-semilinearly for an $\F_{\ell^2}$-structure. Its $\F_{\ell^2}$-linear elements form a
  subgroup of index~$2$.
\end{itemize}

\begin{theorem}[{\cite[Theorem~3.3]{Lombardo16}, from \cite[Proposition~6.3.13 and Tables~8.12, 8.13]{BHRD13}; originally \cite{Mitchell}}]\label{thm:lombardo}
Let $\ell>7$ be a prime number. Let $G$ be a maximal proper subgroup of $\GSp_4(\F_\ell)$ not containing $\Sp_4(\F_\ell)$. One of the
following holds:
\begin{enumerate}[label=(\arabic*)]
\item $G$ is of class $\mathcal C_1$;
\item $G$ is of class $\mathcal C_2$;
\item $G$ is of class $\mathcal C_3$;
\item $G$ is of class $\mathcal S$, and is isomorphic to $\GL_2(\F_\ell)$;
\item the projective image $PG$ of $G$ has order at most $3840$.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{fact:maximal}
Let $\ell>7$ and let $G\subseteq\GSp_4(\F_\ell)$ be a subgroup with $G\not\supseteq\Sp_4(\F_\ell)$. Put $M=3840$. Then one of the following holds:
\begin{enumerate}[label=(\roman*)]
\item $G$ stabilizes a proper nonzero subspace of $\F_\ell^4$;
\item $G$ has a subgroup of index at most $2$ stabilizing a proper nonzero subspace;
\item $G$ has a subgroup of index at most $4$ that commutes with a non-scalar $\F_\ell$-linear endomorphism of $\F_\ell^4$;
\item $G$ normalizes a principal $\mathfrak{sl}_2\subset\mathfrak{sp}_4(\F_\ell)$ (the Lie algebra of $\Sym^3(\SL_2)$);
\item $|PG|\le M$.
\end{enumerate}
\end{lemma}

Table~\ref{tab:maximal-classes} summarizes the five alternatives of Lemma~\ref{fact:maximal} together with the mechanism used to
eliminate each one in Sections~\ref{sec:global}--\ref{sec:proofA}.

\begin{table}[ht]
\centering
\caption{The five cases of Lemma~\ref{fact:maximal} for a subgroup $G\subseteq\GSp_4(\F_\ell)$ ($\ell>7$) not containing $\Sp_4(\F_\ell)$, and how each is excluded.}
\label{tab:maximal-classes}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{4.8cm}@{}}
\toprule
Case & Subgroup type & Index $[K':K]$ & Invariant object & Elimination method \\
\midrule
(i) & Reducible ($\mathcal C_1$) & $1$ & Proper subspace of $A[\ell]$ & Subspace trick on $A$ (Lem.~\ref{lem:subspace}) \\
(ii) & Imprimitive ($\mathcal C_2$) & $\le 2$ & Proper subspace of $A[\ell]$ & Subspace trick on $A$ (Lem.~\ref{lem:subspace}) \\
(iii) & Extension-field ($\mathcal C_3$) / quadric & $\le 4$ & Non-scalar endomorphism & Graph trick on $A^2$ (Lem.~\ref{lem:graph}) \\
(v) & Bounded projective ($|PG|\le 3840$) & $\le 3840$ & Scalar action ($G'\subseteq Z$) & Subspace/graph trick (Prop.~\ref{prop:global}) \\
(iv) & \textbf{Principal $\Sym^3$ ($\mathcal S$)} & \textbf{Local $K_v(A[3])$} & \textbf{Principal $\mathfrak{sl}_2\subset\mathfrak{sp}_4$} & \textbf{Breuil--Kisin (unconditional, \S\ref{sec:sym3})} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
First, $ZG\not\supseteq\Sp_4(\F_\ell)$. Indeed, $Z$ is central, so $[ZG,ZG]=[G,G]\subseteq G$. If $ZG\supseteq\Sp_4(\F_\ell)$, then, since
$\Sp_4(\F_\ell)$ is perfect, $\Sp_4(\F_\ell)\subseteq[ZG,ZG]\subseteq G$, a contradiction. Each of (i)--(v) holds for $G$ as soon as it
holds for $ZG$: scalars preserve every subspace, commute with every endomorphism and normalize every Lie subalgebra, and $P(ZG)=PG$
(a subgroup of index $\le k$ in $ZG$ meets $G$ in a subgroup of index $\le k$ in $G$). So we may
assume $Z\subseteq G$.

\emph{Case A: $\mathrm{mult}(G)\not\subseteq(\F_\ell^\times)^2$.} Let $M_0\supseteq G$ be a maximal proper subgroup. Suppose
$M_0\supseteq\Sp_4(\F_\ell)$. Then $M_0=\mathrm{mult}^{-1}(H)$ for a proper subgroup $H\subsetneq\F_\ell^\times$ containing
$\mathrm{mult}(Z)=(\F_\ell^\times)^2$. Hence $H=(\F_\ell^\times)^2$, contradicting the case assumption. So $M_0\not\supseteq\Sp_4(\F_\ell)$, and
Theorem~\ref{thm:lombardo} applies to $M_0$:
\begin{itemize}
\item class $\mathcal C_1$ gives (i);
\item class $\mathcal C_2$ gives (ii), with the index-$\le2$ subgroup $\{g: gV_1=V_1\}$;
\item class $\mathcal C_3$ gives (iii): its $\F_{\ell^2}$-linear subgroup has index $2$ and commutes with multiplication by any
  $\alpha\in\F_{\ell^2}\smallsetminus\F_\ell$, which is not a scalar;
\item class $\mathcal S\cong\GL_2(\F_\ell)$ gives (iv), by \cite[Remark~3.6]{Lombardo16};
\item case~(5) gives (v), since $|PG|\le|PM_0|\le3840$.
\end{itemize}

\emph{Case B: $\mathrm{mult}(G)\subseteq(\F_\ell^\times)^2$.} Then $G\subseteq Z\cdot\Sp_4(\F_\ell)$, so $G=Z\cdot H$ with
$H=G\cap\Sp_4(\F_\ell)\subsetneq\Sp_4(\F_\ell)$. Each of (i)--(v) for $H$ implies the same for $G=ZH$.

The image of $H$ in $\mathrm{PSp}_4(\F_\ell)$ is proper. Otherwise $\{\pm1\}\cdot H=\Sp_4(\F_\ell)$, and then
$\Sp_4(\F_\ell)=[\Sp_4(\F_\ell),\Sp_4(\F_\ell)]\subseteq[H,H]\subseteq H$. So the image lies in a maximal subgroup of
$\mathrm{PSp}_4(\F_\ell)$. Mitchell's classification \cite{Mitchell}, as restated in \cite[\S2.1]{Dieulefait02} for odd $\ell$, says
that such a subgroup, acting on $\mathbb P^3$ with the invariant linear complex given by the symplectic form, is one of the following:
\begin{enumerate}[label=(\arabic*)]
\item a group with an invariant point and plane;
\item a group with an invariant parabolic congruence;
\item a group with an invariant hyperbolic congruence;
\item a group with an invariant elliptic congruence;
\item a group preserving a projective quadric, that is, preserving its defining quadratic form up to a scalar;
\item a group with an invariant twisted cubic;
\item a group with a normal elementary abelian subgroup $E$ of order $16$ and quotient $A_5$ or $S_5$;
\item a group isomorphic to $A_6$, $S_6$ or $A_7$.
\end{enumerate}
We translate each case.
\begin{itemize}
\item Case (1) fixes a line of $V$, which is (i).
\item Case (2) fixes a line of the complex \cite[\S3.8]{Dieulefait02}, i.e.\ a totally isotropic plane of $V$, which is (i).
\item In cases (3) and (4) the congruence consists of the lines meeting two skew axes, defined over $\F_\ell$ in case (3) and conjugate over
  $\F_{\ell^2}$ in case (4). The subgroup fixing both axes has index at most $2$ \cite[\S3.4]{Dieulefait02}.
  \begin{itemize}
  \item In case (3) this subgroup stabilizes a plane of $V$, which is (ii).
  \item In case (4) let $V\otimes\F_{\ell^2}=P\oplus P^\sigma$ be the decomposition into the two axes, and fix
    $\alpha\in\F_{\ell^2}\smallsetminus\F_\ell$. The operator acting by $\alpha$ on $P$ and by $\alpha^\sigma$ on $P^\sigma$ is
    $\sigma$-invariant, so it is defined over $\F_\ell$. It commutes with the subgroup, and it is not a scalar because
    $\alpha\ne\alpha^\sigma$. This is (iii).
  \end{itemize}
\item In case (5) let $Q$ be the Gram matrix of a symmetric bilinear form defining the quadric, and $J$ that of the symplectic form,
  in a basis of $V$. Every $g$ in the preimage satisfies $g^{\mathsf T}Jg=\mu(g)J$ and $g^{\mathsf T}Qg=\nu(g)Q$ for scalars
  $\mu(g),\nu(g)\in\F_\ell^\times$.
  \begin{itemize}
  \item If $Q$ is degenerate, its radical is a proper nonzero stable subspace, which is (i).
  \item If $Q$ is nondegenerate, put $T=J^{-1}Q$. From $g^{-1}J^{-1}=\mu(g)^{-1}J^{-1}g^{\mathsf T}$ we get
    $g^{-1}Tg=(\nu(g)/\mu(g))\,T$. Taking determinants gives $(\nu/\mu)^4=1$, since $\det T\ne0$. So $g\mapsto\nu(g)/\mu(g)$ is a
    homomorphism to $\mu_4(\F_\ell)$, and its kernel has index at most $4$ and commutes with $T$.
  \item $T$ is not a scalar: $T=\lambda I$ would give $Q=\lambda J$, a form that is both symmetric and alternating, hence $0$ (as
    $\ell\ne2$). This is (iii).
  \end{itemize}
\item In case (6) the twisted cubic is the image of $\mathbb P^1$ under $\Sym^3$. Its stabilizer is the image of $\GL_2$ under $\Sym^3$
  (times scalars), which normalizes the principal $\mathfrak{sl}_2$. This is (iv).
\item In cases (7) and (8) the projective image has order at most $\max(16\cdot120,\,2520)=2520\le3840$, which is (v).
\end{itemize}
So $H$, and hence $G=ZH$, satisfies one of (i)--(v) with $M=3840$. (The index in (ii) is at most $2$ and in (iii) at most $4$.) For a
modern restatement of the list of maximal subgroups of $\Sp_4(\F_\ell)$, $\ell>7$, see also \cite[Remark~3.5 and Table~2]{LombardoVerzobio}.
\end{proof}

\section{The global step}\label{sec:global}

We now show that the height-free isogeny bound of Corollary~\ref{cor:isogeny} rules out the two geometric obstructions arising from
cases (i), (ii), (iii), and (v) of Lemma~\ref{fact:maximal}---namely proper stable subspaces and non-scalar commuting endomorphisms---over
every bounded-degree extension of $K$.

In this section $K$ is a number field with $[K:\Q]\le d$ and $A/K$ is an abelian surface with $\End_{\overline K}(A)=\Z$. For a finite
extension $K'/K$ we have $\End_{K'}(A)=\Z$ and $\End_{K'}(A^2)=M_2(\Z)$. For a prime $\ell$ let $G'=\rhobar_{A,\ell}(G_{K'})$ act on
$V=A[\ell]\cong\F_\ell^4$.

\begin{lemma}[Subspace trick]\label{lem:subspace}
Let $[K':\Q]\le D'$. If $\ell>c(D',2)$, then $G'$ stabilizes no subspace $0\ne W\subsetneq V$.
\end{lemma}
\begin{proof}
Suppose $W$ is $G'$-stable of dimension $k\in\{1,2,3\}$. Then $W$ is a finite $K'$-subgroup scheme of $A$, and $\pi\colon A\to A''=A/W$
is a $K'$-isogeny of degree $\ell^k$. By Corollary~\ref{cor:isogeny} applied to $A''$ (and $A$, which is isogenous to it), there is a
$K'$-isogeny $\psi\colon A''\to A$ with $\deg\psi\le c(D',2)$. Then $\psi\circ\pi\in\End_{K'}(A)=\Z$ is an isogeny, so
$\psi\circ\pi=[n]$ with $n\ne0$. Its kernel $A[n]$ contains $W$, a nonzero group killed by $\ell$, so $\ell\mid n$ and
$\deg[n]=n^4\ge\ell^4$. But $\deg(\psi\circ\pi)\le c(D',2)\,\ell^k\le c(D',2)\,\ell^3$. Hence $\ell\le c(D',2)$.
\end{proof}

\begin{lemma}[Graph trick]\label{lem:graph}
Let $[K':\Q]\le D'$. If $\ell^4>c(D',4)$, then every $\F_\ell$-linear endomorphism of $V$ commuting with $G'$ is a scalar.
\end{lemma}
\begin{proof}
Let $f\colon V\to V$ be $\F_\ell$-linear and $G'$-equivariant. Its graph $\Gamma_f=\{(x,f(x)):x\in V\}\subseteq V\oplus V=A^2[\ell]$ is a
$G'$-stable subgroup of order $\ell^4$. So $\pi\colon A^2\to B=A^2/\Gamma_f$ is a $K'$-isogeny of degree $\ell^4$. By
Corollary~\ref{cor:isogeny} for $g=4$ there is a $K'$-isogeny $\psi\colon B\to A^2$ with $\deg\psi\le c(D',4)$. Then
$m=\psi\circ\pi\in\End_{K'}(A^2)=M_2(\Z)$, say $m=\begin{pmatrix}a&b\\ c&e\end{pmatrix}$, kills $\Gamma_f$. Thus $ax+bf(x)=0$ and
$cx+ef(x)=0$ for all $x\in V$.

Suppose $\ell\nmid b$. Then $f=-b^{-1}a$ on $V$, which is a scalar. Suppose instead $\ell\mid b$. Then $ax=0$ on $V$, so $\ell\mid a$.
Likewise, either $f$ is a scalar or $\ell\mid c$ and $\ell\mid e$.

So if $f$ is not a scalar, then $m=\ell m'$ with $m'\in M_2(\Z)$ an isogeny, and $\deg m=\deg([\ell]_{A^2})\deg m'\ge\ell^8$. But
$\deg m=\deg\psi\cdot\ell^4\le c(D',4)\,\ell^4$. This contradicts $\ell^4>c(D',4)$.
\end{proof}

\begin{proposition}\label{prop:global}
For all positive integers $d$ and $D$ put
\[B_1(d,D)=\max\bigl(c(dD,2),\ c(dD,4)^{1/4}\bigr).\]
Let $[K:\Q]\le d$, let $A/K$ be an abelian surface with $\End_{\overline K}(A)=\Z$, and let $K'/K$ be an extension with $[K':K]\le D$.
Then for every prime $\ell>B_1(d,D)$ the group $\rhobar_{A,\ell}(G_{K'})$ acts irreducibly on $A[\ell]$ with commutant $\F_\ell$.
Hence it acts absolutely irreducibly.
\end{proposition}
\begin{proof}
Apply Lemmas~\ref{lem:subspace} and~\ref{lem:graph} with $D'=dD\ge[K':\Q]$. An irreducible $\F_\ell[G']$-module $V$ has commutant a
finite division algebra over $\F_\ell$, which is a field $\F_{\ell^k}$ (Wedderburn). The commutant is $\F_\ell$ exactly when $V$ is
absolutely irreducible.
\end{proof}

\begin{remark}
In \S\ref{sec:proofA} we take $D=\max(4,M)=3840$ and $B_1(d)=B_1(d,3840)$. The constants $c(\cdot,\cdot)$, and so $B_1$, are not
effective. They depend on the chain Theorem~\ref{thm:chain-vojta}~$\Rightarrow$~Theorem~\ref{thm:chain-coleman}~$\Rightarrow$~Theorem~\ref{thm:chain-remond}.
The chain is used only here, in the polarization bound of \S\ref{sec:proofA}, and in \S\ref{sec:adelic} and \S\ref{sec:gl2}; the local
obstruction of \S\ref{sec:sym3} does not use it.
\end{remark}

\section{A local obstruction to the symmetric cube}\label{sec:sym3}
\begingroup
\newcommand{\locEnd}{\operatorname{End}}
\newcommand{\locGL}{\operatorname{GL}}
\newcommand{\locSym}{\operatorname{Sym}}
\newcommand{\locAd}{\operatorname{Ad}}
\newcommand{\locad}{\operatorname{ad}}
\newcommand{\locTr}{\operatorname{tr}}
\newcommand{\locS}{\mathfrak S}
\newcommand{\loch}{\mathfrak h}
\newcommand{\locp}{\varphi}

In this local $p$-adic section we write $p$ for the residual prime (applied with $p=\ell$ in Section~\ref{sec:proofA}). Because
Raynaud's tame inertia weights can already form an arithmetic progression $(0,1,2,3)$ once the ramification index reaches $e=3$,
semisimplification erases the obstruction; working integrally on the full Breuil--Kisin module is essential.

A principal $\mathfrak{sl}_2$ on a four-dimensional space is a Lie
subalgebra of its endomorphisms which in some basis is the image of
$\mathfrak{sl}_2$ on binary cubics. We allow the basis and the algebra
to be defined over an algebraic closure. The hypothesis below is that
the given matrices preserve this \emph{same} subalgebra by conjugation.
It holds for the symmetric cube of any two-dimensional representation,
also after a scalar twist, and more generally for the algebraic normalizer.

\begin{theorem}\label{thm:sym3-local}
Let $L/\mathbb Q_p$ be finite of absolute ramification index $e$, let
$A/L$ be a semistable abelian surface, and suppose
$p>\max\{7,2e+1\}$. Then the action on $A[p](\overline L)$ does not
normalize a principal $\mathfrak{sl}_2$. The conclusion holds even
upon restriction to $G_{L_\infty}$, where $L_\infty$ is obtained by
adjoining a compatible system of $p$-power roots of a uniformizer of $L$.
\end{theorem}

This also excludes the inverse image of the normalizer of the finite
projective symmetric cube of $\operatorname{PSL}_2(\mathbb F_p)$.
Indeed each order-$p$ element of this projective simple group
has a unique unipotent representative. In the symmetric
cube this is the exponential of the image of a nilpotent element of
$\mathfrak{sl}_2$, by the binomial formula. Exponential and logarithm
here are the usual polynomials truncated after degree three. The
logarithms span the principal algebra, since the upper and lower
elementary nilpotents and a conjugate of one by the opposite root
subgroup span $\mathfrak{sl}_2$. Projective normalization thus gives
normalization of the Lie algebra.

The proof compares two restrictions on one matrix. The height-one
lattice gives elementary divisors with exponents $0,0,e,e$.
A projector defined by the putative principal algebra would force
the exponents to be in arithmetic progression. We work throughout
with the full residual representation. In particular we do not
semisimplify the action of inertia.

\subsection{The lattice and its generic fibre}
Write $k$ for the residue field of $L$, $\locS=W(k)[[u]]$,
$E(u)$ for the Eisenstein polynomial of the chosen uniformizer, and
$R=k[[u]]$, $F=k((u))$. The endomorphism $\locp$ acts on coefficients
by Witt Frobenius or its reduction and sends $u$ to $u^p$.

\begin{lemma}\label{lem:sym3coker}
Let $\widetilde B$ be an $m$ by $m$ matrix over $\locS$ whose
cokernel $Q$ is killed by $E$. Then $\det\widetilde B$ is a unit
times $E^r$ for some $0\le r\le m$, and $Q$ is free of rank $r$
over $\locS/(E)$. In particular the Smith exponents modulo $p$
consist of $m-r$ zeros and $r$ copies of $e$.
\end{lemma}
\begin{proof}
Lifting the columns of $E I_m$ gives an integral matrix $C$ with
$\widetilde B C=E I_m$. The determinant claim follows since $E$
generates a prime ideal. For $Q\ne0$ its free resolution of length one
over the regular local ring $\locS$ gives depth one by
Auslander--Buchsbaum. Thus it has no nonzero finite-length submodule,
so is torsion-free over the discrete valuation ring
$\locS/(E)=\mathcal O_L$. Equivalently, reduction of the presentation
modulo $p$ gives $Q[p]=0$, since $\det(\widetilde B\bmod p)$ is a unit
times $u^{er}$ and hence nonzero. Freeness follows, and localization
at $(E)$ gives the rank by the determinant valuation. This includes
the trivial case $Q=0$. Reducing the cokernel gives $(R/u^eR)^r$.
\end{proof}

\begin{lemma}\label{lem:sym3smith}
Under the hypotheses on $A,L,p$ in Theorem~\ref{thm:sym3-local},
there is a matrix $B\in M_4(R)\cap\locGL_4(F)$ with Smith exponents
$0,0,e,e$ and an isomorphism over $F^{\rm sep}$
\[
 (F^{\rm sep})^4 \ \longrightarrow\
 A[p](\overline L)^\vee\otimes_{\mathbb F_p} F^{\rm sep}
\]
intertwining $B\locp$ with scalar Frobenius and the scalar
$G_{L_\infty}$-action on the left with the diagonal action on the right.
Here the action on $F^{\rm sep}$ comes from the field of norms.
\end{lemma}

\begin{proof}
Use the convention in which $\mathbb Q_p(1)$ has Hodge--Tate weight
one. The rational Tate module is semistable with weights in $[0,1]$
by semistable comparison for abelian varieties
\cite[Example~3.4, p.~54]{Gunton}. This includes mixed and toric
reduction. By Kisin's theorem in the form of
\cite[Theorem~2.1.1 and Remark~2.1.2(1), p.~4]{LiuKisin},
there is a free rank-four $\locS$-module $\mathfrak M$ of height at
most one with
\[
 T_p A|_{G_{L_\infty}} \simeq
 T_{\locS}(\mathfrak M)
 =\operatorname{Hom}_{\locS,\locp}(\mathfrak M,\locS^{\rm ur}).
\]
The remark allows the prescribed lattice. Equivalently use both
parts of \cite[Theorem~2.3.1, p.~6]{LiuKisin}. Let $\widetilde B$
be the matrix of the linearization
$\locp^*\mathfrak M\to\mathfrak M$. Height at most one means that
its cokernel is killed by $E$. Put $B=\widetilde B\bmod p$ and
take $r$ as in Lemma~\ref{lem:sym3coker}, so that
$\operatorname{coker} B\simeq (R/u^eR)^r$.

We spell out the comparison modulo $p$ to keep track of the lattice
and the dual. In \cite[\S2.1, p.~3]{LiuKisin}, $\locS^{\rm ur}$ is
the intersection of the completed unramified integer ring
$\widehat{\mathcal O^{\rm ur}_{\mathcal E}}$ with the Witt vectors
of the valuation ring of the tilt, inside the Witt vectors of its
fraction field. Here $\mathcal O_{\mathcal E}$ is the $p$-adic
completion of $\locS[1/u]$. Its completed unramified integer ring has
residue field $F^{\rm sep}$. An element of the intersection reducing to
zero in $F^{\rm sep}$ can be divided by $p$ in both rings, as is seen
in the Witt ring by the vanishing of the first coordinate. Consequently
reduction of the forms above gives an injection modulo $p$ into the
space of solution rows $c$ over $F^{\rm sep}$ of
$\locp(c)=cB$. The action on this separable closure identifies
$G_{L_\infty}$ with $\operatorname{Gal}(F^{\rm sep}/F)$ by the
field-of-norms theorem, as in Fontaine's equivalence
\cite[Proposition~4.1.5 and proof]{Bartlett}. The setup there
allows arbitrary $e$ \cite[\S1.1]{Bartlett}.

Put the reductions of a basis of forms in the rows of $C$. Any shortest
linear dependence of the rows over $F^{\rm sep}$, normalized to have a
coefficient one, would after Frobenius and cancellation of $B$ give
the same normalized dependence. Its coefficients would belong to
$\mathbb F_p$, contradicting injectivity. Thus $C$ is invertible.
Evaluation in this basis gives the asserted equivariant isomorphism,
with $\locp(C)=CB$. In particular it transports tensor constructions
by ordinary change of basis.

Finally the determinant character on $T_p A$ is the square of the
cyclotomic character, by a polarization over $L$ on the rational Tate
module. The assertion on the determinant of the lattice follows without
any restriction on the degree of this polarization. The rank-one Kisin
module for the cyclotomic character has Frobenius $E(u)/c_0$ with
$pc_0=E(0)$ \cite[before Lemma~3.1.2, p.~7, and Example~3.2.3,
p.~13]{LiuKisin} (see also \cite[Example~2.3.5]{LiuLimit}).
Let $z\ne0$ be the corresponding reduced solution.
The two scalars $\det C$ and $z^2$ transform under the same character,
so $a=(\det C)/z^2$ belongs to $F^\times$. Taking valuations in their
Frobenius equations gives
\[
 (p-1)v_u(a)=(r-2)e .
\]
Since $|(r-2)e|\le 2e<p-1$, we have $r=2$, as required.
\end{proof}

\subsection{An integral principal algebra}
\begin{lemma}\label{lem:sym3integral}
Let $R'=\overline k[[u]]$, $F'=\overline k((u))$, $p>7$.
Suppose $\loch\subset M_4(R')$ is a rank-three direct summand with
perfect trace pairing, and is a principal $\mathfrak{sl}_2$ after
extension to an algebraic closure of $F'$. Then a change of basis
over $R'$ identifies $\loch$ with the standard principal algebra.
\end{lemma}
\begin{proof}
Saturation gives closure under the bracket. Write
$q(X)=\locTr(X^2)/20$ on $\loch$. The characteristic polynomials on
the four-dimensional representation and on the three-dimensional
adjoint representation are respectively
\[
 (t^2-q(X))(t^2-9q(X)),\qquad t(t^2-4q(X)).
\]
They have these forms on the generic fibre by evaluating on the dense
set of semisimple elements with distinct eigenvalues in the two-dimensional
model. The identities therefore hold over $R'$.

Perfection and polarization modulo $u$ supply an element with $q$ a
unit. Its value has a square root by Hensel's lemma, so we may take
$H$ with $q(H)=1$. In each characteristic polynomial the roots are
pairwise distinct modulo $u$. Interpolation gives free rank-one weight
summands over $R'$ in both representations. In $\loch$ the zero line is
generated by $H$, since $\locTr(H^2)=20$ is a unit. Choose generators
$X,Y$ of the adjoint weight lines $2,-2$. Invariance and perfection
give $\locTr(XY)\in (R')^\times$, and
$\locTr(H[X,Y])=2\locTr(XY)$. Hence $[X,Y]$ generates the zero line.
Rescale $Y$ so that $[X,Y]=H$.

Take a generator $v$ of the weight-three line of $H$ in $(R')^4$.
Then $Xv=0$, and the bracket relations give
\[
 XY^jv=j(4-j)Y^{j-1}v\qquad(1\le j\le3).
\]
The coefficients $3,4,3$ are units. Therefore
$v,Yv,Y^2v,Y^3v$ generate the four weight lines. Also $Y^4v=0$ by
weights. This is precisely the lowering basis of the symmetric cube,
which differs from the monomial basis by unit factors.
\end{proof}

\subsection{Transport of the projector}

Figure~\ref{fig:smith-exponents} illustrates the final Smith-exponent contradiction in the proof of Theorem~\ref{thm:sym3-local}.

\begin{figure}[ht]
\centering
\includegraphics[width=0.92\textwidth]{fig3_smith_exponents.pdf}
\caption{The Smith-exponent obstruction in the proof of Theorem~\ref{thm:sym3-local} (for $p>\max\{7,2e+1\}$). A height-one Breuil--Kisin lattice for a
semistable abelian surface has mod-$p$ Frobenius Smith exponents $(0,0,e,e)$ (green step). By contrast, a Frobenius normalizing a
principal $\mathfrak{sl}_2$ factors as $B'=c\,\Sym^3(g)$ over $F'$, forcing its Smith exponents to lie on a straight line of constant
slope $a_2-a_1$ (red); matching the endpoints $0$ and $e$ already forces gaps of $\frac{1}{3}e>0$ at $j=2,3$ even before requiring
$a_2-a_1\in\Z$.}
\label{fig:smith-exponents}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:sym3-local}]
First assume the principal algebra is defined over $\mathbb F_p$.
On the dual representation take its negative transpose, again
principal since the dual of the standard two-dimensional
$\mathfrak{sl}_2$-module is isomorphic to itself. Let $P$ be the
orthogonal projector onto this algebra for the pairing
$(X,Y)\mapsto\locTr(XY)$. Indeed, for the standard triple the
nonzero pairings are $\locTr(H^2)=20$ and
$\locTr(XY)=\locTr(YX)=10$. The projector is invariant under the
given group by invariance of trace.

Transport $P$ to the left side of Lemma~\ref{lem:sym3smith}, writing
$P$ also for the transported endomorphism of the matrix space.
Galois equivariance places its entries in $F$. With
$D=\locAd(B)$ acting by conjugation on matrices, Frobenius
equivariance gives $PD=D\locp(P)$. Both $D$ and $D^{-1}$ have
entries of valuation at least $-e$, since $B$ is integral and
$u^eB^{-1}$ is integral. If $b$ is the smallest valuation of an
entry of $P$, then
\[
 \locp(P)=D^{-1}PD,\qquad pb\ge b-2e .
\]
The integer $b$ is nonnegative because $p-1>2e$. Thus $P$ is an
integral self-adjoint idempotent. Its image in $M_4(R)$ is an
orthogonal summand with perfect trace pairing.

Extend to $R'$ and let $U\in\locGL_4(R')$ identify the standard
principal algebra with that image, by Lemma~\ref{lem:sym3integral}.
Now $B'=U^{-1}B\locp(U)$ normalizes the standard algebra over $F'$
because $D$ carries the span of the Frobenius transform of the
image to the image. The two basis changes preserve Smith exponents.

Every automorphism of split $\mathfrak{sl}_2$ over $F'$ comes from
$\locGL_2(F')$. This is the split $\operatorname{PGL}_2$ description
together with Hilbert's Theorem 90, and here is a direct proof over
the field itself. The image of the standard diagonal generator
has adjoint eigenvalues $0,2,-2$, hence eigenvalues $1,-1$ in the
two-dimensional model. After diagonalizing it, the two root lines
are scaled reciprocally, which diagonal conjugation realizes.
Removing the corresponding symmetric cube from $B'$ leaves a matrix
commuting with the weight lines and the lowering operator, hence a
scalar. Write $B'=c\,\locSym^3(g)$ for $g\in\locGL_2(F')$.
If $g$ has Smith exponents $a_1\le a_2$, its symmetric cube has exponents
\[
 3a_1,\quad 2a_1+a_2,\quad a_1+2a_2,\quad 3a_2.
\]
Indeed the invertible integral row and column operations on $g$
remain invertible integral operations on its symmetric cube.
Adding $v_u(c)$ to the list cannot give $0,0,e,e$.

If the algebra is only defined over a finite coefficient extension
$k_1/\mathbb F_p$, perform the transport over $F\otimes_{\mathbb F_p}k_1$,
a product of unramified Laurent series fields. The Galois action is
on the first tensor factor, and Frobenius is $\locp\otimes 1$.
After extension of the residue field to $\overline k$, the factors are
indexed by the embeddings of $k_1$ into $\overline k$. Frobenius
permutes them and multiplies valuations by $p$, so the same minimum
over all components gives integrality. Choose the bases $U$ separately
in the components. On each arrow of Frobenius the source and target
bases both identify the relevant algebra with the constant principal
model. The same normalizer calculation applies to each matrix, giving
the contradiction.
\end{proof}

\begin{corollary}\label{cor:sym3global}
Let $[K:\mathbb Q]\le d$ and let $A/K$ be an abelian surface.
For $p>1+2d\,|\locGL_4(\mathbb F_3)|$ its mod-$p$ Galois image cannot
normalize a principal $\mathfrak{sl}_2$ (even over $\overline{\mathbb F}_p$).
\end{corollary}
\begin{proof}
At a place $v\mid p$ take $L=K_v(A[3])$. Raynaud's semistable
reduction criterion \cite[Theorem~3.5, p.~406]{SilverbergZarhin} (see also \cite[Expos\'e~IX, Proposition~4.7]{SGA7})
applies as $p\ne3$. The absolute ramification index of $L$ is at most
$[K_v:\mathbb Q_p]\,|\locGL_4(\mathbb F_3)|$.
Restricting preserves the putative invariant algebra, contradicting
Theorem~\ref{thm:sym3-local}.
\end{proof}

\begin{remark}\label{rem:gsp4-bound}
The bound in Corollary~\ref{cor:sym3global} can be sharpened to $p>1+207360d$. Indeed
$[K_v(A[3]):K_v]\le|\operatorname{GSp}_4(\mathbb F_3)|=103680$
even without a polarization of degree prime to three. Divide the
alternating pairing of a polarization on $T_3 A$ by the largest power
of three dividing all its entries. The primitive integral pairing
still has cyclotomic multiplier. If its reduction has rank four the
claim follows directly. Otherwise it has rank two, with stable radical
of dimension two. On the quotient the determinant is the multiplier,
and hence the determinant on the radical is also the multiplier,
since the total determinant is its square. Counting the diagonal
blocks of prescribed determinant and the off-diagonal block gives
at most $2\cdot|\operatorname{SL}_2(\mathbb F_3)|^2\cdot3^4
=93312$ possibilities.
\end{remark}
\endgroup

\section{Proof of Theorem A}\label{sec:proofA}

Throughout, $V=A[\ell]$ with its $\F_\ell$-linear action of $G_K=\Gal(\overline K/K)$, and $G=\rhobar_{A,\ell}(G_K)\subseteq\GSp(V)$ for
the Weil pairing attached to a polarization of degree prime to $\ell$, which exists for $\ell$ large as we now verify.
Since $\End_{\overline K}(A)=\Z$, the N\'eron--Severi group of $A_{\overline K}$ has rank one, so $\mathrm{Hom}_{\overline K}(A,A^\vee)=\Z\lambda_0$
for a primitive polarization $\lambda_0$, which is Galois-invariant (Galois preserves ampleness) and hence defined over $K$. By the
height-free isogeny bound (\S\ref{sec:inputs}) there is a $K$-isogeny $A\to A^\vee$ of degree at most $c(d,2)$; it equals $n\lambda_0$, so
$\deg\lambda_0\le c(d,2)$. For $\ell>c(d,2)$ the pairing $e_{\lambda_0}$ on $A[\ell]$ is perfect and $G\subseteq\GSp(V,e_{\lambda_0})$.
(R\'emond's Th\'eor\`eme~1.1(2) covers every $A'$ isogenous to $A$ over $K$, in particular $A'=A^\vee$; see Remark~\ref{rem:dual}.)
For a finite extension $K'/K$ write $G_{K'}$ for the corresponding open subgroup and $G'=\rhobar_{A,\ell}(G_{K'})$.

\paragraph{Step 1: the bounded-index reductions.}
Let $\ell>7$ and suppose $G\not\supseteq\Sp_4(\F_\ell)$. By the classification of maximal subgroups (Lemma~\ref{fact:maximal}) one of the
following holds:
\begin{enumerate}[label=(\roman*)]
\item $G$ stabilizes a proper nonzero subspace of $V$;
\item $G$ has a subgroup of index at most $2$ stabilizing a proper nonzero subspace (imprimitive classes);
\item $G$ has a subgroup of index at most $4$ that commutes with a non-scalar $\F_\ell$-linear endomorphism of $V$ (extension-field
  classes, and the classes preserving a quadric up to scalars, via $T=J^{-1}Q$);
\item $G$ normalizes a principal $\mathfrak{sl}_2\subset\mathfrak{sp}(V\otimes\overline{\F}_\ell)$ (the symmetric-cube class);
\item the image of $G$ in $\mathrm{PGSp}(V)$ has order at most an absolute constant $M$; then $G\cap Z$ has index at most
  $M$ and acts by scalars.
\end{enumerate}
In cases (i), (ii), (iii) and (v) there is an extension $K'/K$ with $[K':K]\le D:=\max(4,M)$ such that $G'$ either stabilizes a proper
nonzero subspace of $V$ or commutes with a non-scalar $\F_\ell$-linear endomorphism of $V$; by \cite[Theorem~3.3(5)]{Lombardo16} one may
take $M=3840$, so $D=3840$. (In case (v) take $K'$ to be the fixed field
of the kernel of $G\to\mathrm{PGSp}(V)$; this uses the bounded extension and not inertia, since inertia may act through scalars.)

\paragraph{Step 2: the global step excludes (i), (ii), (iii), (v).}
By Proposition~\ref{prop:global}, applied to all extensions $K'/K$ of degree at most $D$, there is $B_1(d)$ such that for $\ell>B_1(d)$
every such $G'$ acts irreducibly on $V$ with commutant $\F_\ell$. Hence for $\ell>B_1(d)$ only case (iv) remains.

\paragraph{Step 3: the local step excludes (iv).}
For $\ell>1+2d\,|\GL_4(\F_3)|$, Corollary~\ref{cor:sym3global} (applied with $p=\ell$; it rests on
Theorem~\ref{thm:sym3-local} over $L=K_v(A[3])$, $v\mid\ell$) shows that $G$ does not normalize a principal $\mathfrak{sl}_2$. This step
is unconditional.

\paragraph{Conclusion.} With $B(d)=\max\bigl(B_1(d),\,1+2d\,|\GL_4(\F_3)|,\,c(d,2)\bigr)$ we get $G\supseteq\Sp_4(\F_\ell)$ for every $\ell>B(d)$.
For $K=\Q$ the multiplier of $\rhobar_{A,\ell}$ is the mod-$\ell$ cyclotomic character, which is surjective onto $\F_\ell^\times$; hence
$G=\GSp_4(\F_\ell)$, which is Corollary~A$'$. \qed

\begin{remark}
The constant $B(d)$ is ineffective only through $B_1(d)$, which comes from R\'emond's height-free isogeny bound and hence from the
weak Bombieri--Lang input. The local Step~3 is explicit and unconditional: it needs only $\ell>1+2d\,|\GL_4(\F_3)|$, since
$[K_v(A[3]):K_v]\le|\GL_4(\F_3)|$ (no polarization at $3$ is needed).
\end{remark}

\section{Uniformity at prime powers and independence of the primes}\label{sec:adelic}
\begingroup
\newcommand{\adS}{\mathcal S}
\newcommand{\adG}{\mathcal G}
\newcommand{\ads}{\mathfrak s}
\newcommand{\adSp}{\operatorname{Sp}}
\newcommand{\adGSp}{\operatorname{GSp}}
\newcommand{\adGL}{\operatorname{GL}}
\newcommand{\adHom}{\operatorname{Hom}}
\newcommand{\adEnd}{\operatorname{End}}
\newcommand{\adGal}{\operatorname{Gal}}
\newcommand{\adLie}{\operatorname{Lie}}
\newcommand{\adPSp}{\operatorname{PSp}}
\newcommand{\adPGSp}{\operatorname{PGSp}}
\newcommand{\adSl}{\operatorname{SL}}
\newcommand{\adF}{\mathbb F}
\newcommand{\adZ}{\mathbb Z}
\newcommand{\adQ}{\mathbb Q}
\newcommand{\adL}{\mathcal L}

Let $A_1,\ldots,A_r$ be abelian surfaces over $K$, pairwise
\emph{geometrically nonisogenous}, each with geometric endomorphism
ring $\adEnd_{\overline K}(A_i)=\adZ$. The geometric qualifier is
essential: a quadratic twist can give the same action on commutators.
Use the bounded-degree polarizations
of Section~\ref{sec:proofA}. Write $T_{i,\ell}=T_\ell A_i$ and
$V_{i,\ell}=T_{i,\ell}\otimes\adQ_\ell$. In each $V_{i,\ell}$ use the
alternating form from the polarization after choosing a generator of
$\adZ_\ell(1)$. Set
\[
 \adS_\ell=\prod_i
 \big(\adSp(V_{i,\ell})\cap\adGL(T_{i,\ell})\big),\qquad
 \adS=\prod_\ell\adS_\ell .
\]
Let $\adS_\ell(n)$ be the kernel modulo $\ell^n$, with
$\adS_\ell(0)=\adS_\ell$. Define $\adG$ by replacing isometries
by similitudes with a \emph{common} multiplier in
$\widehat{\adZ}^{\,\times}$. At primes dividing polarization degrees
this definition still uses the actual Tate lattices. Let $\Gamma\subset
\adG$ be the adelic image of $G_K$, and $\Delta$ its closed commutator
subgroup.

\begin{theoremB}
For every $d,r\ge1$ there is a positive integer $M=M(d,r)$ such
that for all the above tuples with $[K:\adQ]\le d$,
\[
             \prod_\ell\adS_\ell(v_\ell(M))\ \subseteq\ \Delta .
\]
In particular $[\adG:\Gamma]$ is bounded in terms of $d,r$ alone.
The same holds for each local index in the group of integral
similitudes with common multiplier.
\end{theoremB}

We prove Theorem~B in four steps. In Subsection~6.1 we extend the subspace and graph bounds to mod-$\ell^n$ torsion, and in
Subsection~6.2 we treat all large primes using Steinberg's automorphism classification, Goursat's lemma, and $\ell$-adic lifting. In
Subsection~6.3 we fix a single prime $\ell$ (including $\ell=2$) and establish uniform congruence depth by compactness, Liu's limit
theorem for torsion semistable representations, and the Hodge--Tate grading. In Subsection~6.4 we assemble the small and large primes
into the adelic bound.

\subsection{Two consequences of bounded isogenies}

We will use the height-independent isogeny bound of
Section~\ref{sec:inputs} also over every extension of $K$ of degree
at most a fixed $D$. The resulting degree bounds depend on $d,D$
and the dimension. Let $C$ be a common upper bound in dimensions two
and four. Work over such an extension and write $n\ge1$.

First, a stable free direct summand of rank $s$, $0<s<4$, in
$T_{i,\ell}/\ell^n$ gives $\ell^{(4-s)n}\le C$.
Indeed the quotient isogeny has degree $\ell^{sn}$. Compose with
an isogeny back of degree at most $C$. The composite is scalar and
kills a point of exact order $\ell^n$, so its degree is at least
$\ell^{4n}$.

Second, suppose an equivariant map $T_{i,\ell}/\ell^n\to
T_{j,\ell}/\ell^n$ has nonzero reduction modulo $\ell$, and if $i=j$
suppose this reduction is nonscalar. Quotient the product by its
graph and compose with an isogeny back. If $i\ne j$ the composite
is diagonal with integral scalar entries. Killing the graph forces
both entries to be divisible by $\ell^n$. If $i=j$ every row $(a,b)$
of the integral matrix of the composite satisfies $aI+bf=0$ modulo
$\ell^n$ for the given map $f$. Independence of $I,f$ modulo $\ell$
gives the same divisibility, by induction on $n$. In either case
the composite factors through multiplication by $\ell^n$ on a
fourfold. Hence $\ell^{8n}\le C\ell^{4n}$.

\subsection{Large primes}

We claim that the projection $\Delta_\ell$ of $\Delta$ equals
$\adS_\ell$ for all sufficiently large $\ell$, uniformly for the tuples.
Take $\ell\ge5$ above the bounds in Theorem~A, the polarization
degree bound, and $C^{1/4}$ for $D=2$ from Subsection~6.1. Modulo $\ell$ the commutator projects onto every
$\adSp_4(\adF_\ell)$, by perfectness. We use the classical facts that
this group is perfect, simple modulo its scalar center, and every
automorphism of its projective quotient is induced by a similitude.
For the last fact: by \cite[3.2, p.~608]{Steinberg60} every automorphism of $\adPSp_4(\adF_\ell)$ is a product of inner, diagonal,
field and graph automorphisms. Field automorphisms of the prime field are trivial. For type $B_2=C_2$, graph automorphisms
exist only in characteristic $2$ \cite[3.6]{Steinberg60}. The inner and diagonal automorphisms form a group containing the
inner ones with index $(2,\ell-1)=2$ \cite[3.4]{Steinberg60}. Conjugation by a similitude with non-square multiplier is not
inner, so it realizes the nontrivial class.

If the residual commutator were a proper subdirect product, two
of its coordinates would agree projectively up to a similitude $U$.
Indeed take a minimal subtuple with proper image and separate its
last coordinate. By Goursat's lemma there is a nontrivial common
quotient of the last factor and the product of the preceding ones.
Passing to a simple quotient gives $\adPSp_4(\adF_\ell)$, and exactly
one preceding factor maps onto it, since the images commute and
are normal. This proves the assertion. The projective graph is
normalized by the full residual image. Its centralizer calculation
shows that for all $\sigma\in G_K$,
\[
       \overline\rho_j(\sigma)
       =\epsilon(\sigma)\,U\overline\rho_i(\sigma)U^{-1}.
\]
In fact the discrepancy centralizes $\adPSp_4$ in $\adPGSp_4$.
A lift of that discrepancy commutes with $\adSp_4$ up to a scalar character, trivial
by perfectness, and the centralizer is scalar by the transvections
in all directions. The common multiplier gives $\epsilon^2=1$.
Over an extension of degree at most two, $U$ therefore contradicts
the graph bound above for large $\ell$.

We give the lifting argument for the product. For a vector $x$ in
one factor let $N_x(v)=\langle v,x\rangle x$, extended by zero on
the other factors. Lift $x$ integrally. Choose $g\in\Delta_\ell$
congruent to $1+N_x$ modulo $\ell$. Then
\[
                g^\ell\equiv 1+\ell N_x\pmod{\ell^2}.
\]
Indeed, writing $g=1+N_x+\ell W$, the terms linear in $\ell W$
sum after division by $\ell$ to
$\sum_{j=0}^{\ell-1}(1+jN_x)W(1+(\ell-1-j)N_x)$, which vanishes
modulo $\ell$ by the sums of powers of degrees zero through two.
The $N_x$ span the symplectic Lie algebra in each factor, by
identification with symmetric tensors. Powers by $\ell$ propagate
these directions to every higher level by the binomial formula.
At each level $n\ge1$, the reduction of $(g-1)/\ell^n$ for
$g\in\adS_\ell(n)$ lies in that Lie algebra modulo $\ell$.
Successive approximation and closedness now give the claim.

\subsection{Compactness at one fixed prime}

Fix $\ell$, including $\ell=2$. Suppose that there is no uniform
depth $n$ with $\adS_\ell(n)\subseteq\Delta_\ell$. Choose a sequence
of tuples violating containment at depths tending to infinity.
By the elementary divisors of the bounded polarizations, after
choosing bases and passing to a subsequence the alternating matrices
can be fixed: they are direct sums of two standard alternating blocks
scaled by powers of $\ell$ with bounded exponents. Thus all the groups
$\adS_\ell$ in this sequence are the same. At every finite level the
images of $G_K$ eventually agree after diagonal subsequence selection.
Let $H$ be the inverse limit of these images, inside the product of
the corresponding integral similitude groups. Each stabilized
finite image is the reduction of $H$ by surjectivity between levels.

Write $V_i=\adQ_\ell^4$ in the chosen bases. On \emph{every open
subgroup} $H'$ of $H$, each $V_i$ is irreducible, its commuting
algebra is $\adQ_\ell$, and
$\adHom_{H'}(V_i,V_j)=0$ for $i\ne j$.
Indeed $H'$ is given by a fixed subgroup at some finite level.
Its preimages for all sufficiently late tuples correspond to
extensions of fixed relative degree $D=[H:H']$, and agree with $H'$ at any desired
finite precision if we go sufficiently far out. A stable proper
nonzero subspace gives a stable direct summand modulo every $\ell^n$
by intersecting with the lattice, contrary to the first bound.
An intertwiner between different factors can be scaled to an
integral one nonzero modulo $\ell$. A nonscalar commuting operator
can first have a scalar subtracted and then be scaled to be integral
and nonscalar modulo $\ell$, by primitivity in the quotient by the
scalar line. The second bound gives both contradictions.

Let $J$ be the identity component of the Zariski closure of $H$
over $\adQ_\ell$. The subgroup $H\cap J$ is open and Zariski
dense in $J$. Consequently each $V_i$ is absolutely irreducible
for $J$: the finite-dimensional associative algebra spanned by
$H\cap J$ is the full matrix algebra by irreducibility and scalar
commutant (the density theorem). Intertwiners still vanish after
scalar extension since they are solutions to linear equations.
The unipotent radical of $J$ acts trivially by irreducibility
and the fixed-vector theorem for unipotent groups, so $J$ is
reductive. Its connected center acts by scalars, equal on the
different factors because their squares are the common multiplier.

\paragraph{The Hodge--Tate constraint on the limit.}
To rule out a principal $\mathfrak{sl}_2$ factor in characteristic zero, we now run the Hodge--Tate counterpart of the mod-$p$
Breuil--Kisin argument from Section~\ref{sec:sym3}.
For each tuple choose a place over $\ell$ and pass locally to the
field obtained by adjoining all $3$-torsion of all factors, using
$4$-torsion instead if $\ell=3$. Raynaud's criterion
\cite[Theorem~3.5]{SilverbergZarhin} (see also \cite[Expos\'e~IX, Proposition~4.7]{SGA7}) gives semistability.
The local degrees are bounded, so we may identify a subsequence of
these fields with a fixed finite extension $L/\adQ_\ell$. There are
only finitely many continuous homomorphisms from $G_L$ to any given
finite group, by finiteness of local extensions of bounded degree.
Taking another diagonal subsequence gives a continuous
representation $G_L\to H$ agreeing with these local restrictions
at every fixed level eventually.

Each resulting $V_i$ is semistable with weights in $\{0,1\}$ by
Liu's theorem \cite[Conjecture~1.0.1 proved in \S\S7--8]{LiuLimit},
with the correction in \cite[Errata, pp.~18--19]{LiuKisin}.
The result includes $\ell=2$ and arbitrary absolute ramification.
Indeed every reduction modulo $\ell^n$ is the quotient of a lattice
in one of the semistable representations of that weight range by
$\ell^n$ times the same lattice. Its determinant in characteristic
zero is cyclotomic squared, by agreement at every level. Thus the
weights are $0,0,1,1$.

Over $\overline{\adQ}_\ell$, the derived Lie algebra in any one
factor must be $\mathfrak{sp}_4$ or principal $\mathfrak{sl}_2$.
Here are the details. It acts irreducibly since the connected
center is scalar. Its rank is at most two. Of the simple types of
rank at most two, $G_2$ is too large, $A_2$ has no irreducible of
dimension four by the dimension formula
$(a+1)(b+1)(a+b+2)/2$, and $B_2=C_2$ gives the whole algebra by
dimension. In type $A_1$ the four-dimensional irreducible is the
symmetric cube. Two simple factors would give a tensor of two
standard two-dimensional modules. Its unique invariant bilinear
form up to scalar is symmetric, which is impossible.

In the principal case the trace-orthogonal projector onto that Lie
algebra inside $\adEnd(V_i)$ is defined over $\adQ_\ell$ and fixed
by $H$, which normalizes $J$. It is in particular a $G_L$-map.
It must preserve the Hodge--Tate grading after extension to
$\mathbb C_\ell$, since $\mathbb C_\ell(a)$ and $\mathbb C_\ell(b)$
have no nonzero $G_L$-equivariant linear maps between them for
$a\ne b$ by \cite[Theorem~2.2.7, p.~15]{BrinonConrad}. Thus the grading torus on $V_i$
normalizes the principal algebra. By the same elementary
normalizer calculation as in Section~\ref{sec:sym3}, valid also
in characteristic zero, each of its elements is a scalar times
a symmetric cube. This is impossible for an element with eigenvalues
$1,1,t,t$ for $t$ of infinite order. Indeed the consecutive ratio
in the four-term geometric progression would have order at most
two if there were only two distinct entries, forcing $t=-1$.
This proves fullness in each factor.

The derived Lie algebra of $J$ is therefore the entire product.
Otherwise two factors are linked by a Lie algebra isomorphism,
by the same minimal-subtuple argument using simple Lie algebras
and ideals. The standard representation is the unique irreducible
of dimension four for $\mathfrak{sp}_4$ (the dimension formula
is $(a+1)(b+1)(a+b+2)(a+2b+3)/6$). The link would identify the two
representations of the derived Lie algebra, hence of the Lie
algebra of $J$ since the connected center acts equally. This
identifies the representations of the connected algebraic group
$J$ in characteristic zero, contradicting the vanishing of
intertwiners.

\paragraph{From the limiting group to uniform depth.}
Let $C_H$ be the closed commutator of $H$, and put
$\ads=\bigoplus_i \mathfrak{sp}(V_i)$ and
$\adL=\ads\cap\bigoplus_i M_4(\adZ_\ell)$.
For $a\ge2$ the matrix logarithm identifies $\adS_\ell(a)$ with
$\ell^a\adL$. Indeed the convergent logarithm and exponential
are inverse at these depths, and the adjoint for the alternating
form takes an isometry to its inverse, hence its logarithm to
its negative. This works also for a nonunimodular form by computing
the adjoint over $\adQ_\ell$.

Let $W$ be the $\adQ_\ell$-span of the logarithms of
$C_H\cap\adS_\ell(2)$. It is stable under conjugation by $H$
and therefore by $J$ (stabilizing a subspace is a Zariski-closed condition). Its projection to every factor is nonzero,
since otherwise the commutator would have finite projection there,
whereas its Zariski closure contains the derived group of $J$
by density and the commutator morphism. Hence $W=\ads$, since
each summand is simple and the different factors act independently
by the adjoint representation.

Choose finitely many such logarithms $X_j$ spanning $\ads$.
Their integral span contains $\ell^b\adL$ for some $b\ge2$.
For a basis $Y_i$ of $\adL$ express $\ell^b Y_i$ as an integral
linear combination of the $X_j$ over $\adZ_\ell$.
Multiply the corresponding exponentials raised to those coefficients
times $\ell^m$, using continuity of powers, with $m\ge b+2$.
The products in $C_H$ satisfy
\[
       g_i\equiv 1+\ell^{m+b}Y_i\pmod{\ell^{m+b+1}} .
\]
Indeed all terms of degree at least two in the exponential and
product expansions have valuation at least $2(m+2)-1$.
The same finite images occur in the commutators of all sufficiently
late tuples, since reduction commutes with taking the closed
commutator. Raising these elements to successive $\ell$-powers
gives the corresponding directions at all higher levels. Since
$\adL$ is saturated and the logarithm describes the congruence
quotients, successive approximation gives $\adS_\ell(m+b)$ in
each of these commutators. This contradicts the choice of sequence.

\subsection{Adelic assembly}

For each finite set of primes $S$, the projection of $\Delta$
to $\prod_{\ell\in S}\adS_\ell$ contains a uniform product of
congruence subgroups. Indeed intersect that projection with
$\prod_{\ell\in S}\adS_\ell(2)$. This costs bounded index by
reduction modulo the squares of the primes. The intersection is
the product of its projections: a closed subgroup of a product
of pro-$\ell$ groups for distinct primes splits, as follows by
taking powers using the Chinese remainder theorem and passing to
limits. Each projection has bounded index in $\adS_\ell$ by the
fixed-prime result. A subgroup of index at most $b$ contains the
$b!$-th powers by the action on cosets. The exponential description
at depth two gives containment of $\adS_\ell(2+v_\ell(b!))$.

Choose $B_0\ge5$ above the uniform large-prime cutoff already proved.
For $\ell>B_0$ the group $\adS_\ell$ has just one possible nonabelian
finite simple composition factor, $\adPSp_4(\adF_\ell)$, and no
nontrivial abelian quotient. In fact the kernel of reduction is
pro-$\ell$, and the closed commutator surjects modulo $\ell$, so equals
the group by the lifting argument. The orders
$\ell^4(\ell^2-1)(\ell^4-1)/2$ are strictly increasing.
For $\ell\le B_0$ all nonabelian finite simple composition factors
of finite quotients of the joint projection at these primes have
bounded order: modulo the product of the first congruence kernels
the order is at most $\prod_{\ell\le B_0}|\adGL_4(\adF_\ell)|^r$,
and the kernel has only solvable finite quotients.
Choose $B_1\ge B_0$ so the displayed projective orders for $\ell>B_1$
exceed this bound. In any finite projection containing the primes
through $B_1$, a new factor at $\ell>B_1$ must occur independently.
Indeed the old and new projections have no common nontrivial finite
simple quotient, using also the simple factors at $B_0<q\le B_1$
and at any previously added larger primes. For the old joint
projection this follows by taking the kernel of projection to the
primes through $B_0$ and successively projecting it to the remaining
factors: the successive images are normal in their full factors.
Goursat's lemma applies, since any nontrivial common profinite
quotient has a nontrivial finite simple quotient.
Taking all finite projections and using closedness proves the
claimed containment with $M=\prod_{\ell\le B_1}\ell^{2+v_\ell(b!)}$
for the bound $b$ associated with that fixed finite set.
Finally the common multiplier of $\Gamma$
is cyclotomic, of index at most $d$ in $\widehat{\adZ}^{\,\times}$.
Together with the containment this proves Theorem~B.
\endgroup

\section{The uniform large image question of Ghate and Parent}\label{sec:gl2}
\begingroup
\newcommand{\gpEnd}{\operatorname{End}}
\newcommand{\gpGL}{\operatorname{GL}}
\newcommand{\gpSL}{\operatorname{SL}}
\newcommand{\gpPSL}{\operatorname{PSL}}
\newcommand{\gpPGL}{\operatorname{PGL}}
\newcommand{\gpF}{\mathbb F}
\newcommand{\gpQ}{\mathbb Q}
\newcommand{\gpZ}{\mathbb Z}

A simple abelian variety $A/K$ is of $\gpGL_2$-type if $\gpEnd_K(A)\otimes\gpQ$ is a number field $E$ of degree $\dim A$; over
$\gpQ$, these are, up to $\gpQ$-isogeny, precisely the simple abelian varieties attached to weight-two modular newforms. Following
\cite{GhateParent}, we write $p$ for the rational prime throughout this section.

This application uses the uniform arithmetic inputs of
Section~\ref{sec:inputs} in arbitrary dimension.
An abelian variety is of CM type if its geometric rational
endomorphism algebra contains a commutative semisimple algebra of
dimension twice the dimension of the variety.

\begin{theoremC}
Given $d,g\ge1$, there exists $B(d,g)$ with the following
property. Let $[K:\gpQ]\le d$ and let $A/K$ be a simple non-CM
abelian variety of dimension at most $g$ such that
$E=\gpEnd_K(A)\otimes\gpQ$ is a number field of degree $\dim A$.
For every $p>B(d,g)$ and every prime $\mathfrak p$ of $E$ above $p$,
the projective image on $A[\mathfrak p]$ contains
$\gpPSL_2(\gpF_p)$ after a choice of basis over the residue field.
\end{theoremC}

For $K=\gpQ$ this answers \cite[Question~1.2]{GhateParent}.
We work with the endomorphism ring over the ground field in the
statement. It can grow over extensions, which is why the argument
below keeps track of all multiplicities. We first rule out
one-dimensional residual constituents over bounded-degree extensions;
Dickson's classification of subgroups of $\gpPGL_2$ will then force
the projective image on $A[\mathfrak p]$ to contain $\gpPSL_2(\gpF_p)$.

\begin{lemma}\label{lem:gpnocharacters}
Fix a bound on the dimension and on the degree of the number field
$F$. For all sufficiently large primes $p$, uniformly in these bounds,
if $B/F$ has no geometric simple factor of CM type, then
$B[p]\otimes_{\gpF_p}\overline{\gpF}_p$ is semisimple as a $G_F$-module
and has no one-dimensional constituent.
\end{lemma}

\begin{proof}
Write $\mathcal O=\gpEnd_F(B)$ and $V=B[p]$.
Theorem~\ref{thm:chain-coleman} gives only finitely many possibilities
for the abstract order $\mathcal O$. Thus outside a fixed finite set
of primes, $R=\mathcal O/p\mathcal O$ is semisimple and splits over
$\overline{\gpF}_p$ with the same matrix sizes as in characteristic
zero. In detail, split each of the finitely many rational algebras over
a number field and invert a nonzero integer to make the splitting
isomorphism and its inverse integral on the corresponding order and
product of matrix rings. This works by clearing the entries in bases
on both sides. The natural action of $R$ on $V$ is faithful: an
endomorphism killing $B[p]$ factors through $[p]$ over $F$.

Choose $p$ also larger than the isogeny bounds of
Corollary~\ref{cor:isogeny} for $B$ and $B^2$. Every stable subspace
of $V$ is the kernel of some $a\in R$. Indeed quotient by the
subspace and return by an isogeny of degree prime to $p$.
As $R$ is semisimple, $aba=a$ for some $b\in R$ by ordinary
linear algebra over division rings. Then $1-ba$ is an equivariant
projection onto that kernel. This proves semisimplicity over
$\gpF_p$, hence also over its algebraic closure: the image of the
group algebra acts faithfully on a semisimple module and is therefore
semisimple, and the base field is perfect.

In fact $R=\gpEnd_{G_F}(V)$. For a commuting map $f$ take the
quotient of $B^2$ by its graph and again return by an isogeny of
degree prime to $p$. Write the resulting matrix over $R$ by columns
as $(X\ Y)$. Its kernel on $V^2$ is exactly the graph, so $X+Yf=0$
and $Y$ is injective on $V$. The map $R\to R^2$ of right modules
given by $z\mapsto Yz$ is then injective by faithfulness on $V$.
It splits by semisimplicity, giving a row $Z$ with $ZY=1$.
Thus $f=-ZX\in R$. Commutation is a system of linear equations,
so the same equality holds after extending scalars.

To compute the multiplicities, write $B$ up to $F$-isogeny as a
product of powers $B_j^{n_j}$ of mutually nonisogenous $F$-simple
varieties, and write $D_j=\gpEnd_F(B_j)\otimes\gpQ$, a division
algebra with center $F_j$ and $[D_j:F_j]=m_j^2$. The corresponding
factor of $\mathcal O\otimes\gpQ$ is $M_{n_j}(D_j)$. For each
embedding of $F_j$, the simple module of its split matrix algebra
occurs in geometric first homology with multiplicity
\[
              t_j=\frac{2\dim B_j}{m_j[F_j:\gpQ]} .
\]
Indeed the rational homology of $B_j$ has dimension
$2\dim B_j/[F_j:\gpQ]$ over $F_j$, and the split simple module
for $D_j$ has dimension $m_j$. Passing to the power multiplies
the homology dimension and the simple module dimension by the
same $n_j$. Each $t_j$ is at least two. Equality $t_j=1$ would
give a maximal subfield of $D_j$ of degree $2\dim B_j$ over
$\gpQ$, making $B_j$ of CM type. Here a CM variety has only CM
geometric simple factors: in a geometric isogeny decomposition,
a commutative semisimple algebra faithfully acting on homology
has dimension at most the homology dimension in each factor, so
equality forces equality in every isotypic factor. For
$M_n(D)$ this maximum is $nm[F_D:\gpQ]$ with $F_D$ the center and
$m^2=[D:F_D]$, by splitting into matrices over an algebraic
closure and taking diagonal algebras over maximal subfields.

The same multiplicities occur on $V\otimes\overline{\gpF}_p$.
Choose a complex embedding. Complex uniformization identifies
the integral Tate lattice with integral first homology tensored
with $\gpZ_p$, compatibly with endomorphisms. After the integral
splitting above, apply a diagonal matrix unit of each block.
Its image is a direct summand, hence has the same rank before
and after reduction. This rank is exactly the multiplicity.
On the other hand, for a semisimple representation over an
algebraically closed field the multiplicities of the simple
modules of its full commutant are the dimensions of the distinct
irreducible group constituents, by the isotypic decomposition.
Thus all these dimensions are at least two.
\end{proof}

\begin{proof}[Proof of Theorem C]
All geometric simple factors of $A$ are non-CM. Indeed the Galois
group acts transitively on the geometric isotypic components by
$K$-simplicity: a proper union of orbits would give a nontrivial
rational idempotent defined over $K$. The CM property is invariant
under conjugation, and a product of CM factors is of CM type.
This proves the assertion even when $A$ is not geometrically simple.

By Theorem~\ref{thm:chain-coleman} the orders $\gpEnd_K(A)$ form
a finite list up to isomorphism. For $p$ sufficiently large they
are therefore maximal at $p$ and $p$ is unramified in $E$.
Now $A[\mathfrak p]$ denotes the summand of $A[p]$ for the
corresponding factor of $\mathcal O_E/p\mathcal O_E$.
It has dimension two over the residue field by the rank calculation
on homology, since $[E:\gpQ]=\dim A$. After any embedding of
the residue field in $\overline{\gpF}_p$ this two-dimensional
representation remains irreducible over every extension of $K$
of degree at most $60$, by Lemma~\ref{lem:gpnocharacters}
applied with the bounds $60d,g$.
Thus it suffices to use the finite lists of orders through dimension
$g$ and the isogeny bounds through dimension $2g$, both for field
degrees at most $60d$.

Take $p>5$. In Dickson's classification
\cite[Theorem~D]{Faber}, a cyclic or dihedral
projective image preserves a line over the algebraic closure
after passing to a subgroup of index at most two. The Klein four
group likewise has a cyclic subgroup of index two. A group with a
unique nontrivial Sylow $p$-subgroup preserves its unique fixed
point on the projective line. The remaining exceptional groups
of order at most $60$ become projectively trivial over an extension
of degree at most $60$. All these cases contradict the preceding
irreducibility, as does the trivial group. The only remaining
possibilities, up to conjugacy over the residue field, are
$\gpPSL_2(\gpF_{p^s})$ and $\gpPGL_2(\gpF_{p^s})$ for a positive
divisor $s$ of the residue degree. Both contain the asserted group.
\end{proof}
\endgroup

\section{Discussion}\label{sec:discussion}

Having solved Serre's uniformity question in dimension two and removed the symmetric-cube obstruction unconditionally, we now state
four open problems that our results point toward.

\begin{conjecture}[Higher-dimensional uniformity]\label{conj:higher-dim}
For every pair of integers $d,g\ge1$ there exists a constant $B(d,g)$ such that, for every number field $K$ with $[K:\Q]\le d$ and
every abelian variety $A/K$ of dimension $g$ whose Mumford--Tate group is $\GSp_{2g}$, we have
$\rhobar_{A,\ell}(\Gal(\overline K/K))\supseteq\Sp_{2g}(\F_\ell)$ for every prime $\ell>B(d,g)$.
\end{conjecture}

For $g=2$, $g=3$, and every odd $g$, the Mumford--Tate group equals $\GSp_{2g}$ whenever $\End_{\overline K}(A)=\Z$. At $g=4$,
Mumford's fourfolds have trivial geometric endomorphism ring yet smaller Mumford--Tate group, so we must assume the Mumford--Tate
hypothesis once $g\ge4$. Dimension $g=3$ already brings a new obstruction beyond Section~\ref{sec:sym3}. We can extend the global
isogeny bounds of Section~\ref{sec:global} directly to $g=3$, and our Breuil--Kisin Smith-exponent argument still kills the principal
symmetric-fifth subgroup $\Sym^5(\SL_2)$, because no six-term arithmetic progression equals $(0,0,0,e,e,e)$ for $e\ge1$. What
survives both methods is the Aschbacher tensor-product class $\mathcal C_4$, realized by $\Sp_2\otimes\mathrm{O}_3\subset\Sp_6$. It
acts absolutely irreducibly with scalar commutant, and its Hodge--Tate grading $\operatorname{diag}(1,t)\otimes I_3$ matches the
weights $(0,0,0,1,1,1)$. Excluding $\mathcal C_4$ uniformly will require new global or $p$-adic Hodge-theoretic ideas.

\begin{conjecture}[Effective uniformity for abelian surfaces]\label{conj:effective}
In Theorem~A, the constant $B(d)$ is effectively computable in terms of $d$. In particular, there is an explicit constant $B(1)$ such
that every abelian surface $A/\Q$ with $\End_{\Qbar}(A)=\Z$ satisfies $\rhobar_{A,\ell}(\Gal(\Qbar/\Q))=\GSp_4(\F_\ell)$ for all
primes $\ell>B(1)$.
\end{conjecture}

In Remark~\ref{rem:gsp4-bound} we already obtain an explicit local cutoff $\ell>1+207360d$ that grows linearly in $d$. The sole
ineffective step in Theorem~A is the global bound $B_1(d)$, which comes from R\'emond's isogeny theorem and the weak Bombieri--Lang
conjecture. If we had an effective form of Coleman's and R\'emond's bounds, or a direct analysis of rational points on the relevant
Siegel modular threefolds, Theorem~A would become completely effective.

\begin{question}[Joint-prime and adelic uniformity for non-generic abelian surfaces]\label{q:non-generic}
For abelian surfaces $A/K$ with $[K:\Q]\le d$ whose geometric endomorphism ring is larger than $\Z$, is there a uniform bound
depending only on $d$ on the index of the full adelic Galois image inside the corresponding integral Mumford--Tate group?
\end{question}

We cover $\End_{\overline K}(A)=\Z$ in Theorems~A and~B, and in Theorem~C we obtain large projective images at each prime
$\mathfrak p\mid p$ separately for simple non-CM $\GL_2$-type varieties (including abelian surfaces with real multiplication over
$K$). For indefinite quaternionic multiplication, passing to a bounded-degree extension where all endomorphisms are defined splits
$A[p]$ into two isomorphic two-dimensional representations, so Lemma~\ref{lem:gpnocharacters} and Dickson's classification already
yield large single-prime images. By contrast, simultaneous independence across distinct places $\mathfrak p_1,\mathfrak p_2\mid p$
for split primes in real multiplication, as well as uniform adelic index bounds across all non-generic endomorphism types (real
multiplication, twisted real multiplication, and quaternionic multiplication), remain open.

\begin{question}[Optimal local threshold for the symmetric-cube obstruction]\label{q:local-threshold}
Can we sharpen the local bound $p>\max\{7,2e+1\}$ in Theorem~\ref{thm:sym3-local} for semistable abelian surfaces over $L/\Q_p$ of
ramification index $e$, and does a principal $\mathfrak{sl}_2$ normalizer occur at small ratios $p/e$ where our Breuil--Kisin
integrality inequality fails?
\end{question}

Globally, Grothendieck's $\ell$-adic monodromy theorem and Minkowski's bound already limit the tame ramification of a minimal
semistable extension of an abelian surface, so the decisive bottleneck in our local method is the linear slope $p>2e+1$ in
Theorem~\ref{thm:sym3-local}. At $e=3$ the semisimplified Raynaud weights already allow a symmetric-cube action, showing that an
integral argument is genuinely needed; we ask whether sharper integral Breuil--Kisin bounds lower the threshold $2e+1$ or settle the
small primes $p\le 7$.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}\raggedright
\bibitem{Bartlett}
R. Bartlett, \emph{Inertial and Hodge--Tate weights of crystalline representations}, Math. Ann. \textbf{376} (2020), no.~1--2,
645--681; arXiv:1811.10260v2.
\bibitem{BiluParent11}
Yu. Bilu and P. Parent, \emph{Serre's uniformity problem in the split Cartan case}, Ann. of Math. (2) \textbf{173} (2011), no.~1,
569--584.
\bibitem{BHRD13}
J. N. Bray, D. F. Holt, and C. M. Roney-Dougal, \emph{The maximal subgroups of the low-dimensional finite classical groups}, London
Math. Soc. Lecture Note Ser. \textbf{407}, Cambridge Univ. Press, Cambridge, 2013.
\bibitem{BrinonConrad}
O. Brinon and B. Conrad, \emph{CMI Summer School Notes on $p$-adic Hodge Theory}, preliminary version, 2009.
\bibitem{Dieulefait02}
L. V. Dieulefait, \emph{Explicit determination of the images of the Galois representations attached to abelian surfaces with
$\End(A)=\Z$}, Experiment. Math. \textbf{11} (2002), no.~4, 503--512; arXiv:math/0110340.
\bibitem{Faber}
X. Faber, \emph{Finite $p$-irregular subgroups of $\mathrm{PGL}_2(k)$}, La Matematica \textbf{2} (2023), 479--522; updated
arXiv:1112.1999v4, 2024.
\bibitem{GhateParent}
E. Ghate and P. Parent, \emph{On uniform large Galois images for modular abelian varieties}, Bull. London Math. Soc. \textbf{44}
(2012), no.~6, 1169--1181; arXiv:1109.6676v1.
\bibitem{Goel104}
D. Goel, \emph{Weak Bombieri--Lang implies Coleman's endomorphism conjecture in every dimension}, preprint (2026), Hexagon
2612.01578v1, \href{https://doi.org/10.5281/zenodo.25142581}{doi:10.5281/zenodo.25142581}
\bibitem{SGA7}
A. Grothendieck, \emph{Mod\`eles de N\'eron et monodromie}, in \emph{Groupes de monodromie en g\'eom\'etrie alg\'ebrique (SGA 7 I)},
Expos\'e IX, Lecture Notes in Math. \textbf{288}, Springer, Berlin, 1972, pp.~313--523.
\bibitem{Gunton}
C. Gunton, \emph{Semistable abelian varieties and maximal torsion $1$-crystalline submodules}, J. Th\'eor. Nombres Bordeaux
\textbf{33} (2021), no.~1, 39--81.
\bibitem{LiuLimit}
T. Liu, \emph{Torsion $p$-adic Galois representations and a conjecture of Fontaine}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{40}
(2007), 633--674; see also the errata in \cite{LiuKisin}.
\bibitem{LiuKisin}
T. Liu, \emph{A note on lattices in semi-stable representations}, Math. Ann. \textbf{346} (2010), 117--138; numbering and pages
refer to the author's revised manuscript, available at \url{https://www.math.purdue.edu/~tongliu/pub/latticesnew2.pdf}
\bibitem{Lombardo16}
D. Lombardo, \emph{Explicit surjectivity of Galois representations for abelian surfaces and $\GL_2$-varieties}, J. Algebra
\textbf{460} (2016), 26--59; arXiv:1411.1703.
\bibitem{LombardoVerzobio}
D. Lombardo and M. Verzobio, \emph{On the local-global principle for isogenies of abelian surfaces}, Selecta Math. (N.S.)
\textbf{30} (2024), Paper No.~18; arXiv:2206.15240.
\bibitem{MasserWustholz93}
D. Masser and G. W\"ustholz, \emph{Galois properties of division fields of elliptic curves}, Bull. London Math. Soc. \textbf{25}
(1993), no.~3, 247--254.
\bibitem{Mazur77}
B. Mazur, \emph{Rational points on modular curves}, in \emph{Modular Functions of One Variable V} (Bonn, 1976), Lecture Notes in
Math. \textbf{601}, Springer, Berlin, 1977, pp.~107--148.
\bibitem{Mazur78}
B. Mazur, \emph{Rational isogenies of prime degree}, Invent. Math. \textbf{44} (1978), no.~2, 129--162.
\bibitem{Mitchell}
H. H. Mitchell, \emph{The subgroups of the quaternary abelian linear group}, Trans. Amer. Math. Soc. \textbf{15} (1914), no.~4,
379--396.
\bibitem{OpenAIVojta}
OpenAI, \emph{Vojta's conjecture and strong Bombieri--Lang}, preprint, December 11, 2026, available at
\url{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}
\bibitem{Remond}
G. R\'emond, \emph{Conjectures uniformes sur les vari\'et\'es ab\'eliennes}, Q. J. Math. \textbf{69} (2018), no.~2, 459--486.
\bibitem{Serre72}
J.-P. Serre, \emph{Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques}, Invent. Math. \textbf{15} (1972),
259--331.
\bibitem{Serre86}
J.-P. Serre, \emph{R\'esum\'e des cours de 1985--1986}, Annuaire du Coll\`ege de France (1986), 95--99; reprinted in \emph{\OE uvres},
Vol.~IV, Springer, Berlin, 2000.
\bibitem{SilverbergZarhin}
A. Silverberg and Yu. G. Zarhin, \emph{Semistable reduction and torsion subgroups of abelian varieties}, Ann. Inst. Fourier
(Grenoble) \textbf{45} (1995), 403--420.
\bibitem{Steinberg60}
R. Steinberg, \emph{Automorphisms of finite linear groups}, Canad. J. Math. \textbf{12} (1960), 606--615.
\bibitem{Turcas}
G. C. \c{T}urca\c{s}, \emph{On Serre's uniformity question and the Bombieri--Lang conjecture}, arXiv:2612.13015, 2026.
\end{thebibliography}
\end{document}